\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.12in,bottom=1.09in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}

\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\calC}{\mathcal C}
\newcommand{\FB}{\mathcal F_B}
\newcommand{\ind}{\mathbf 1}
\newcommand{\TT}{\mathsf T}
\newcommand{\eps}{\varepsilon}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\dtrdeg}{dtrdeg}
\DeclareMathOperator{\rank}{rank}
\allowdisplaybreaks[1]
\title[Periodic filters for a divisor kernel]{Periodic filters for a divisor kernel and differential relations among truncated Fourier transforms}
\hypersetup{pdftitle={Periodic filters for a divisor kernel and differential relations among truncated Fourier transforms},pdfauthor={Rui Hao}}
\author{Rui Hao}
\dedicatory{\upshape This is the tenth paper in the series \emph{Complex Geometry of Integers}.}
\date{}
\begin{document}
\begin{abstract}
We determine the minimum number of periodic filters needed to recover
all residue classes of a regularized Cauchy transform of the divisor
function. The unweighted transform is given, and each additional
transform can be evaluated at finitely many algebraic arguments.
For a period $q>2$ the minimum is $\varphi(q)/2$ for complex
weights. Binary weights attain this bound except at $q=12$, where
three filters are necessary and sufficient. At period $12$ we give
a criterion for two filters with prescribed allowed weights. For
three distinct allowed values, the criterion holds exactly for affine
images of $\{0,1,2\}$, $\{0,1,3\}$ and $\{0,1,4\}$.
The lower bound allows
differentially algebraic extensions, whereas the constructions use
only dilations, reflection and linear combinations. We prove joint
differential algebraic independence for primitive character twists
at algebraic arguments, up to reflection. We then determine all
differential relations among the Fourier transforms of the divisor
sine series truncated at rational endpoints.
\end{abstract}
\maketitle
\section{Introduction and results}
Let $\tau(n)=\sum_{d\mid n}1$ for $n\ge1$. For a periodic weight
$w:\Z\to\C$ define
\begin{equation}\label{kernel}
 \psi_n(z)=\frac1{z-n}+\frac1n,\qquad
 \calC_w(z)=\sum_{n\in\Z\setminus\{0\}}\tau(|n|)w(n)\psi_n(z).
\end{equation}
Write $\calC=\calC_1$. The filter $w$ returns the whole function
$\calC_w$. A binary filter selects a set of residue classes by assigning
the values $0$ and $1$. We determine the smallest collection of filters
from which all individual classes can be recovered.

The normalization matters. Interpolating $w$ on $\Z$ by a finite
Fourier sum $W$ gives a product $W\calC$ with all the prescribed
residues. The difference $W\calC-\calC_w$ is entire. We will show
that it is differentially transcendental over the field generated
by the unfiltered data whenever $w$ takes different values on two
classes having the same greatest common divisor with the period.

\subsection{The data and allowed operations}
We work with germs at ordinary points, with derivation
$\partial=\dd/\dd z$. Each assertion uses finitely many germs
on a common domain, which may be shrunk. Let $\FB$ be the relative
differential algebraic closure, among such germs, of the differential
field generated over $\C(z)$ by algebraic functions and $\calC(g)$
at nonconstant algebraic arguments $g$. Equivalently one may use
field operations, differentiation and finitely many adjunctions of
solutions of nonzero algebraic differential equations over the field
already obtained. A function is \emph{recoverable} from additional
filters if it is differentially algebraic over the differential field
obtained by adjoining finitely many of their permitted evaluations
to $\FB$. Differential independence means algebraic independence of
all derivatives including order zero. We write $\dtrdeg$ for differential
transcendence degree.

The notation $\FB$ also describes the kernel with residue equal to
the number of ordered factorizations into two integers greater than one.
Indeed, put
\[
 B_w(z)=\sum_{n\ne0}\big(\tau(|n|)-2+\ind_{|n|=1}\big)w(n)\psi_n(z),
 \qquad B=B_1 .
\]
Then $B_w-\calC_w=-2\sum_{n\ne0}w(n)\psi_n+
\sum_{n=\pm1}w(n)\psi_n$. For a class $a\ne0\bmod q$,
\[
 \sum_{n\equiv a\bmod q}\psi_n(z)
 =\frac{\pi}{q}\left(\cot\frac{\pi(z-a)}q+\cot\frac{\pi a}q\right).
\]
For the zero class, omitting $n=0$, the sum is
$(\pi/q)\cot(\pi z/q)-1/z$. These corrections and their algebraic
pullbacks are differentially algebraic over $\C(z)$.
Thus either kernel gives the same problem, even for binary filters.

\begin{theorem}[Minimum number of filters]\label{cost}
Suppose $q>2$ and $\calC$ is given as above. To recover
$\calC_{\ind_{n\equiv a\bmod q}}$ for every $a$, the minimum number of
additional $q$-periodic filters is as follows, with $g_0=\gcd(2,q)$.
\[
\begin{array}{lcc}
\toprule
\text{Allowed arguments of each filter}&\text{Complex}&\text{Binary}\\
\midrule
 z &q-\tau(q)&q-\tau(q)\\
 z,-z &(q-g_0)/2 &(q-g_0)/2\\
 \text{Nonconstant algebraic functions} &\varphi(q)/2&
 \varphi(q)/2+\ind_{q=12}\\
\bottomrule
\end{array}
\]
For $q=1,2$ no additional filters are needed. The last row is attained
using just constant linear combinations and evaluations at $\pm z/d$,
$d\in\N$. Allowing the values $0,\pm1$ removes the exception.
\end{theorem}

For example, at period $12$ the binary costs in the three rows are
$6,5,3$. In the last row a pair of complex filters suffices. The
obstruction for a pair of binary filters comes from a determinant
which must be a unit in a Laurent polynomial ring. A nonzero determinant alone does not suffice.
Theorem~\ref{thm:alphabet} characterizes the sets of allowed weights
for which two filters suffice at this period. For instance,
$\{0,1,4\}$ works but $\{0,1,5\}$ does not
(Corollary~\ref{cor:threeweights}).

\subsection{Fourier transforms}
Consider the divisor sine series and its truncated transform
\begin{equation}\label{sine}
 D(x)=\sum_{n\ge1}\frac{\tau(n)}n\sin(2\pi nx),\qquad
 I_r(z)=\int_0^r D(x)\e^{-2\pi\ii zx}\,\dd x,\qquad 0<r\le1.
\end{equation}
We use $L^2(0,1)$ convergence, which follows from
$\tau(n)=O_\eps(n^\eps)$. Thus $I_r$ is entire and independent
of the convention for $D$ at discontinuities.
Let $A_d$ consist of all rationals in $(0,1]$ with reduced denominator
$d$, so $A_1=\{1\}$.
\begin{theorem}[Rational truncations]\label{windows}
For every finite $E\subset\Q\cap(0,1]$,
\[
 \dtrdeg_{\FB}\FB\langle I_r:r\in E\rangle
   =|E|-\#\{d:A_d\subseteq E\}.
\]
Each complete $A_d$ gives one affine linear relation over $\FB$.
These relations and their derivatives generate every polynomial
relation among the derivatives over $\FB$. In particular $I_r$ belongs
to $\FB$ precisely for $r=1/2,1$ among rational endpoints, and the
family at rational $0<r<1/2$ is differentially independent.
\end{theorem}

\subsection{Background and method}
The series in \eqref{sine} is the specialization $D_{\sin}(1,x)$ of
the Estermann sine series studied by Bettin \cite{bettin}.
Character twists of divisor sums and their transforms involving
modified Bessel functions occur in the summation formulas of Banerjee
and Khurana \cite{bk}. We require the twist
$\tau(n)\chi(n)=(\chi*\chi)(n)$ with the same primitive character
in both factors. We derive our normalization directly.

The untwisted algebraic pullback theorem and the method of separating
squarefree indices are developed in the fifth paper of this series
\cite{companion}. We give a self-contained extension to primitive
characters. Different characters can have the same Bessel argument.
We separate them by averaging over squarefree integers in each reduced
progression before using character orthogonality. The separation of
exponential terms is related to the work of Ostrowski \cite{ost}
and to the use of additive variations in \cite{hel}.
Our proof treats coincidences of polynomial exponents explicitly.

The eighth paper in this series \cite{sampling} counts individual residues
needed to certify linear identities for a prescribed list of dilations.
Here a datum is a meromorphic function germ, and the number of uses of
each selected filter is unrestricted but finite. We first identify
the exact space of differential relations at a fixed argument. We
then pass to a module over a Laurent polynomial ring to account for
changes of argument. The binary construction and the obstruction at
period $12$ use this additional structure.

\subsection{Normalization}
The series in \eqref{kernel} converges normally off its possible poles
since $\psi_n(z)=O_K(|n|^{-2})$ on each compact set $K$ for large $|n|$.
It vanishes at zero. In fact these simple principal parts, the value
at zero and growth $o(R)$ for $R=2+|z|$ outside disks of radius $1/4$
about nonzero integers determine it uniquely. For $|n|\le 2R$ use
$\tau(|n|)\le2\sqrt{|n|}$ and sum the reciprocal distances to get
$O_w(\sqrt R\log R)$. For $|n|>2R$ use $|\psi_n|\le2R/n^2$.
The difference of two such functions is entire and the maximum
principle extends the sublinear bound across the disks. Cauchy's
estimate then proves uniqueness.

\section{Primitive twists at algebraic arguments}
A primitive Dirichlet character is extended by zero on nonunits of its
conductor. We include the character $1$ of conductor one, constant on
all integers. Write $w^\vee(n)=w(-n)$. We have
$\calC_{w^\vee}(z)=-\calC_w(-z)$.
\begin{theorem}\label{thm:twisted}
Take any finite list of pairs $(\chi,g)$ with $\chi$ primitive and $g$
a nonconstant algebraic function of $z$. For each fixed $\chi$ identify
$g$ and $-g$, and take one representative per class. The functions
$\calC_\chi(g)$ are jointly differentially independent over $\C(z)$.
For the nontrivial characters they remain so over $\FB$.
\end{theorem}

\subsection{A Mellin formula}
Let $f$ be the conductor, $\eps=\chi(-1)$,
$G_\chi=\sum_{a=1}^f\chi(a)\e^{2\pi\ii a/f}$, and
\[
 H_\chi(W)=\sum_{n\ge1}\tau(n)\overline{\chi(n)}K_0(\sqrt n\,W),
 \qquad W_\pm=\frac{4\pi}f\,\e^{\pm\ii\pi/4}\sqrt y .
\]
For $\re y>0$, with principal branches,
\begin{equation}\label{mell}
 \calC_\chi(\ii y)=J_\chi(y)
 -\frac{4\pi\ii G_\chi^2}{f^2}
 \big(H_\chi(W_-)+\eps H_\chi(W_+)\big),
\end{equation}
where
\[
 J_\chi(y)=\begin{cases}
 -2\ii\big(\pi(\gamma+\tfrac12\log y)+1/(4y)\big),& f=1,\\
 0,&f>1,\ \eps=1,\\
 2L(1,\chi)^2,&\eps=-1 .
 \end{cases}
\]
Here $\gamma$ denotes Euler's constant. To prove the identity for $y>0$,
pair the terms at $n$ and $-n$ for $n>0$. The kernel after removing
$\tau(n)\chi(n)$ is $-2\ii y/(n^2+y^2)$ for even $\chi$ and
$2y^2/(n(n^2+y^2))$ for odd $\chi$. In $-1<\re s<0$ the Mellin
transform is absolutely convergent and equals
\[
 L(1-s,\chi)^2
 \begin{cases}
 -\ii\pi/\cos(\pi s/2),&\eps=1,\\
 -\pi/\sin(\pi s/2),&\eps=-1 .
 \end{cases}
\]
Moving the inverse Mellin line to $1<\re s<2$ subtracts the residues
of this expression times $y^{-s}$. At zero the odd case contributes
$2L(1,\chi)^2$ after subtraction. For nontrivial even $\chi$ the zero
at $L(0,\chi)$ cancels the possible pole at $s=1$. When $f=1$, expansion
of $\zeta(1-s)=-1/s+\gamma+O(s)$ at zero and $\zeta(0)=-1/2$ at
the second pole give the first line of $J_\chi$. The trigonometric
denominators give exponential decay against the polynomial growth
of $L$ in fixed vertical strips, which follows also from the finite
Hurwitz zeta expansion and Euler--Maclaurin summation.

On the new line apply the primitive functional equation and the
Mellin integral for $K_0$ \cite[25.15.5 and 10.43.19]{dlmf},
\begin{align*}
 L(1-s,\chi)&=\frac{f^{s-1}\Gamma(s)G_\chi}{(2\pi)^s}
 (\e^{-\ii\pi s/2}+\eps\e^{\ii\pi s/2})L(s,\bar\chi),\\
 \int_0^\infty y^{s-1}K_0(\sqrt n\,W_\pm)\,\dd y
 &=\tfrac12\Gamma(s)^2(f/2\pi)^{2s}n^{-s}\e^{\mp\ii\pi s/2}.
\end{align*}
The second identity follows by rotating within $|\arg W|<\pi/2$.
Expanding $L(s,\bar\chi)^2$ absolutely gives \eqref{mell}.
The integral $K_0(v)=\int_0^\infty\e^{-v\cosh u}\,\dd u$ gives normal
convergence and hence the extension to $\re y>0$.

\subsection{A local independence statement}
Let $K$ be the field of convergent Laurent germs in $t^{-1}$ at infinity
with derivation $\partial_t$. Take finitely many distinct pairs
$(\chi_a,W_a)$ with $W_a\in K$,
\[
 W_a=w_at^{k_a}+O(t^{k_a-1}),\qquad \re w_a>0,\qquad
 k_a\in2\Z_{>0}.
\]
\begin{proposition}\label{local}
The functions $H_{\chi_a}(W_a)$ are differentially independent over
$K$ in a common sector about the positive real axis.
\end{proposition}
The arguments $W_a$ may coincide for different characters. We prove
the proposition in the next two sections, then pass to algebraic
arguments. The first step supplies the sectorial uniqueness required
when the pole orders differ.

\section{Exponential terms with several pole orders}
\subsection{A uniqueness lemma}
We use the following elementary form of uniqueness for sums and products
of Gevrey expansions. For background on summability see \cite{bal}.
Say a factor has level $k$ if, up to a fixed integral power of $t$, it
is holomorphic on a neighborhood of a closed sector
$|\arg t|\le\theta$, $|t|\ge r_0$, with $\pi/(2k)<\theta<\pi$,
and there satisfies
\begin{equation}\label{gev}
 \left|u(t)-\sum_{n<N}a_nt^{-n}\right|
 \le C A^N N^{N/k}|t|^{-N}\qquad (N\ge1),
\end{equation}
where the sum starts at zero. Convergent Laurent germs have every level.
\begin{lemma}\label{unique}
A polynomial in finitely many such factors with zero formal Laurent
expansion vanishes on their common sector.
\end{lemma}
\begin{proof}
After multiplication by a power of $t^{-1}$ we can take all factors
bounded and include $t^{-1}$ as a factor. Write $k_1<\cdots<k_m$
for the levels and choose strictly decreasing half-angles
$\theta_j>\pi/(2k_j)$ within the respective sectors. For each large
$r$ replace every level $l>k_j$ in the polynomial by its truncation
of length $N_l(r)=\lfloor\eta r^l\rfloor$, leaving levels at most
$k_j$ untouched. Call the result $P_{j,r}$. It is uniformly bounded
for $|t|\ge r$, $|\arg t|\le\theta_j$. Indeed, by \eqref{gev} along the
ray, $|a_n|\le CA^n n^{n/l}$ for $n\ge1$. A common small $\eta$
bounds each retained term by $C4^{-n}$. Two consequences, with
$s=k_{j+1}$, are
\begin{align*}
 |P_{j,r}-P_{j,R}|&\le C\e^{-cr^s}
 &&(|t|\ge R\ge r,\ |\arg t|\le\theta_j),\\
 |P_{j,r}-P_{j+1,r}|&\le C\e^{-cr^s}
 &&(|t|\ge r,\ |\arg t|\le\theta_{j+1}).
\end{align*}
The first uses the geometric tails of the longer truncations. The
second uses \eqref{gev} for the restored level. On the arc $|t|=2r$
of the first sector, truncating all terms at $N_{k_1}(r)$ costs
$O(\e^{-cr^{k_1}})$ by the same two bounds on individual factors.
In the resulting polynomial every degree below $N_{k_1}(r)$ in $1/t$
cancels. Finite convolutions of the geometric majorants have tails
$O(2^{-N})$ from degree $N$. Hence $|P_{1,r}|\le C\e^{-cr^{k_1}}$
there.

Suppose $|P_{j,r}|\le C\e^{-cr^p}$ on $|t|=2r$, $|\arg t|\le\theta$
for all large $r$, where $p>\rho=\pi/(2\theta)$ and
$\theta>\theta_{j+1}$. If $p<s$, take $R=r^{s/p}$. The first comparison
gives $|P_{j,r}|\le C\e^{-c' r^s}$ on the arc of radius $2R$.
On $r<|t|<2R$, $|\arg t|<\theta$, the harmonic function
\[
 b(t)=\frac{|t|^\rho-r^{2\rho}|t|^{-\rho}}
             {(2R)^\rho-r^{2\rho}(2R)^{-\rho}}\cos(\rho\arg t)
\]
vanishes on the inner arc and sides and takes values in $[0,1]$ on
the outer arc. Subharmonic comparison bounds $\log|P_{j,r}|$ by
$\log C-c' r^s b(t)$. At radius $2r$ in any slightly narrower sector
$b(t)\gg(r/R)^\rho$. Thus we can replace $p$ by
$s-\rho(s/p-1)>p$.

Choose a reserve angle $\theta_*$ strictly between $\theta$ and
$\max(\theta_{j+1},\pi/(2p))$. Iteration using $\pi/(2\theta_*)$
in place of $\rho$ gives lower bounds increasing to $s$. Finitely
many steps therefore suffice to exceed $\pi/(2\theta_{j+1})$,
with the angular loss divided among these steps. The second comparison
passes the estimate to $j+1$ with exponent at most $s$ and strictly
above its angular threshold. If $p\ge s$ this passage is immediate.
At the final level $P_{m,r}$ is the original expression. With the
inner radius now fixed, the same barrier on the final sector gives
$b(t)\gg_t R^{-\rho}$ at each fixed interior point. Letting $R$ tend
to infinity gives vanishing since $p>\rho$.
\end{proof}

\subsection{Separation by polynomial exponents}
Put $L_a=[W_a]_{>0}$, the strictly positive powers of $t$ in $W_a$,
and $h_{a,n}=K_0(\sqrt n\,W_a)$. For fixed $a,n,j$ the amplitude
$\e^{\sqrt n L_a}\partial_t^j h_{a,n}$ satisfies \eqref{gev}
at level $k_a$ up to integral powers and finite sums. Here are the
estimates. For $|\arg v|<\pi$ the normalized function is
\[
 \sqrt{2v/\pi}\,\e^v K_0(v)
 =\frac1{\sqrt\pi}\int_0^\infty
   \e^{-u}u^{-1/2}(1+u/(2v))^{-1/2}\,\dd u .
\]
For $v>0$ this follows by substitution in the defining integral,
and then by continuation. On $|\arg v|\le\pi-\delta$ the Taylor
expansion of the last factor through degree $N-1$ gives, after
integration, coefficients
$\binom{-1/2}{b}\Gamma(b+1/2)/(2^b\sqrt\pi)$ at $v^{-b}$ and error
at most $C_\delta^{N+1}\Gamma(N+1/2)|v|^{-N}$. Indeed
$|1+\lambda u/(2v)|$ is bounded below uniformly for $0\le\lambda\le1$,
so the integral form of the Taylor remainder applies.

For $k=k_a$ choose $\pi/(2k)<\theta<(\pi-|\arg w_a|)/k$.
Substitute $v=\sqrt n W_a=t^k V(1/t)$, $V(0)\ne0$.
The normalized expression for $t^{k/2}\e^{\sqrt n L_a}h_{a,n}$
has an extra convergent factor
$\sqrt{\pi/(2V)}\exp(-\sqrt n(W_a-L_a))$. To reach order $M$ take
$N=\lceil M/k\rceil$. On one fixed disk in $1/t$ the prefactor times
$V^{-b}$ is bounded by $C^{b+1}$. Taylor truncation at $M-kb$
by Cauchy's estimate costs in total at most
$C_1^{M+1}|t|^{-M}\sum_{b<N}\Gamma(b+1/2)$, which satisfies
\eqref{gev} at level $k$, as does the integrated remainder. The power
$k/2$ is integral. Cauchy's formula on circles of radius proportional
to $|t|$ differentiates the remainder estimates on a slightly smaller
sector still above the threshold. Differentiating the exponential
introduces only polynomial factors.

For summation over $n$ we use a narrower common sector. For any fixed
$0<\eta<1$, and finitely many derivatives, there
\begin{equation}\label{unif}
 \tau(n)|\partial_t^j h_{a,n}|
 \le C |t|^C (1+n)^C
 \exp\big(-(1-\eta)\sqrt n\,(\re w_a)|t|^{k_a}\big).
\end{equation}
This follows by the defining integral, $\cosh u\ge1+u^2/2$ and
Cauchy's formula on small relative circles where the corresponding
lower bound for $\re W_a$ holds.

\begin{lemma}\label{groups}
In a polynomial identity over $K$ among the derivatives of
$F_a=H_{\chi_a}(W_a)$, expand each derivative by its series.
For each total polynomial $L=\sum_\nu\sqrt{n_\nu} L_{a_\nu}$
the terms with this polynomial form a finite sum and cancel identically.
The empty sum corresponds to $L=0$.
\end{lemma}
\begin{proof}
After a small rotation of $t$, all leading real parts remain positive,
and any unequal coefficients of the same positive degree among all
possible $L$ have unequal real parts. There are only countably many
forbidden angles. Derivatives change by constant factors under rotation.
Use the rotated coordinate, and order the polynomials lexicographically
by real coefficients from highest degree down. With higher coefficients
fixed, factors of higher degree have only finitely many possible choices.
Indeed at the largest degree every contributing term has positive real
leading coefficient times $\sqrt n$. A bound for their sum leaves
finitely many possibilities. At each successive degree the higher
factors give finitely many fixed shifts, and the factors of that degree
again give positive contributions. Product lengths are bounded. This
also proves that each nonempty subset has a least polynomial.

Write a finite group as $\e^{-L}A_L$. By Lemma~\ref{unique} and the
amplitude estimates, either $A_L$ vanishes identically or it has a
nonzero leading Laurent term along the ray. Each identity extends to
the common narrow sector. Suppose $L_*$ is the least surviving
polynomial. Divide by $\e^{-L_*}$ and sort the larger terms by the
highest degree $j$ of difference. Fix one of the finitely many choices
of higher factors, with real contribution $a$ at degree $j$. If $b$
is the corresponding coefficient of $L_*$ and $S$ the sum of the
degree-$j$ leading contributions, then $a+S\ge b+\delta$ for some
$\delta>0$ by local finiteness. Choose $\eta>0$ small enough that
$a+(1-2\eta)S\ge b+\delta/2$ uniformly, by considering the least
admissible $S$. The fixed factors after division are bounded by a
power of $t$ times $\exp((b-a)t^j+O(t^{j-1}))$ on the ray.
In \eqref{unif} reserve $\exp(-\eta S t^j)$ to sum the degree-$j$
indices. All lower factors sum at polynomial cost by the same bound.
Thus the relative tail for this choice is $O(\exp(-c t^j))$.
The finitely many such tails cannot cancel the leading term of $A_{L_*}$.
\end{proof}

\section{Squarefree projections and character separation}
\subsection{Additive projections}
For a finite prime set $S$ let $M_S=\prod_{p\in S}p$ and put
$\lambda_S(n)=\prod_{p\notin S,\ v_p(n)\ {\rm odd}}p$.
Choose $\xi$ avoiding the zeros of all $L_a$. For $S$ sufficiently
large, and any squarefree $\ell$ coprime to $M_S$, there is a
$\Q$-linear map on the span of the exponents such that
\begin{equation}\label{mark}
 \Lambda_\ell(\sqrt n L_a)=
    \ind_{\lambda_S(n)=\ell}\sqrt n\,L_a(\xi).
\end{equation}
To see this take a basis of the span of the $L_a$ over
$\Q(\sqrt p:p\text{ prime})$. The finitely many coordinates of
the $L_a$ lie in $K_S=\Q(\sqrt p:p\in S)$ for suitable $S$.
In each basis coordinate the subspaces $\sqrt\ell K_S$ form a
direct sum over $\Q$. Indeed products of distinct prime square roots
in any finite set form a basis of the multiquadratic field. Inductively
the sign changes have distinct characters on the basis products.
A new prime square root in the old field would be an eigenvector
for all sign changes and hence a rational multiple of one product,
contradicting the valuation at that prime after squaring. This proves
the assertion by adjoining one square root at a time. Project onto the
indicated summand and evaluate at $\xi$. We enlarge $S$ in advance to
contain the primes of $f_0$, the least common multiple of the conductors.

\begin{lemma}\label{mean}
For each $u\in(\Z/f_0\Z)^\times$, squarefree $\ell$ with
$(\ell,M_S)=1$ and $\ell\equiv u\bmod f_0$ have positive density.
For every nonzero real $b$ the mean of $\e^{\ii b\sqrt\ell}$ over
this set is zero.
\end{lemma}
\begin{proof}
Expand $\mu^2(\ell)=\sum_{d^2\mid\ell}\mu(d)$. For $\ell\le X$
the terms $d>D$ cost at most $X/D$. For fixed $(d,M_S)=1$, write
$\ell=d^2m$. The allowed $m$ lie in reduced progressions modulo
$\operatorname{lcm}(f_0,M_S)$ satisfying $m\equiv d^{-2}u\bmod f_0$.
For $m\le Y=X/d^2$ the sum on each progression differs from its
integral divided by the modulus by $O_{b,d,S,f_0}(1+\sqrt Y)$,
by integrating the absolute derivative. Substitution $v=\sqrt m$
gives the same bound for the integral when $b\ne0$.
For $b=0$ the progression count instead gives density
$\prod_{p\in S}(1-1/p)\prod_{p\notin S}(1-1/p^2)/\varphi(f_0)$
after first letting $X$ and then $D$ tend to infinity.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{local}]
Take a nonzero relation $P$ of least total degree in the derivatives.
For each variable actually used, its evaluated partial derivative
$P_{a,j}$ is nonzero by minimality. Multiply each group identity of
Lemma~\ref{groups} by $\Lambda_\ell(L)$ and sum. Additivity replaces
the multiplier on a product by a sum over its factors. Summing over
the other factors gives the partial derivative, with its multiplicity.
The multiplier is $O(\sum_\nu\sqrt{n_\nu})$, so \eqref{unif} justifies
rearrangement and yields
\[
 0=\sum_{a,j}P_{a,j}(t)L_a(\xi)
 \sum_{\lambda_S(n)=\ell}\tau(n)\overline{\chi_a(n)}
                 \sqrt n\,\partial_t^j h_{a,n}(t).
\]
Choose $t_0$ in the common sector where all these partial derivatives
are finite and nonzero, $A_a=W_a(t_0)$ have positive real parts,
distinct germs have distinct values, and $B_a=W_a'(t_0)\ne0$.
By the integral expansion above, uniformly on a small disk about
$t_0$, $n^{1/4}\e^{\sqrt n W_a}h_{a,n}=
\sqrt{\pi/(2W_a)}+O(n^{-1/2})$. Cauchy's estimates on a smaller disk
and the product rule therefore give
\[
 \partial_t^j h_{a,n}(t_0)=n^{j/2-1/4}\e^{-\sqrt n A_a}
 \left((-B_a)^j\sqrt{\pi/(2A_a)}+O(n^{-1/2})\right).
\]
Let $\alpha$ be the least active $\re A_a$ and $J$ the largest active
order at that real part. All indices in the inner sum except $\ell$
are multiples of $\ell$ at least $2\ell$, so their total is
$O(\ell^C\e^{-\alpha\sqrt{2\ell}})$ by integral comparison.
Divide by $\tau(\ell)\ell^{J/2+1/4}\e^{-\alpha\sqrt\ell}$.
On the progression of Lemma~\ref{mean} the remaining identity is
\[
 \sum_{\re A_a=\alpha}
 c_a\overline{\chi_a(u)}\e^{-\ii(\im A_a)\sqrt\ell}=o(1),
 \qquad
 c_a=P_{a,J}(t_0)L_a(\xi)(-B_a)^J\sqrt{\pi/(2A_a)}
\]
with inactive terms omitted. Multiply by the conjugate of each frequency
and average. For every distinct germ $W$ at this real part we obtain
$\sum_{a:W_a=W}c_a\overline{\chi_a(u)}=0$ for every unit $u$.
Distinct primitive characters induce distinct characters modulo $f_0$.
Orthogonality forces every $c_a=0$, contrary to the choice of $t_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:twisted}]
Adjoining differentially algebraic elements preserves differential
independence. Indeed only finitely many such elements are needed for
any relation. Their derivatives together have finite ordinary transcendence
degree over the original field, by differentiating a minimal equation
of least order with nonzero separant. If $r$ independent elements
became dependent, one would be differentially algebraic over the
enlarged field with the other $r-1$ elements adjoined, by taking a
minimal dependent subfamily. Differentiating as above bounds the
transcendence degree of the derivatives through order $m$ over the
original field by $(r-1)m+O(1)$, since only a fixed extra number of
derivatives of the other elements is needed. This contradicts $r(m+1)$.

Realize all algebraic arguments on their common smooth compact connected
curve. Take a relation over $\C(z)$ using the fewest functions and pick
a pole of an argument. Compositions with arguments regular there are
meromorphic germs. Absorb them into the coefficients. The resulting
polynomial is nonzero, since a vanishing nonzero coefficient polynomial
would give a smaller relation. Continuation takes place on the connected
surface with the argument poles removed, where all compositions are
meromorphic.

Write a local uniformizer as $\kappa t^{-4}$. Choose the argument of
$\kappa$ off a finite exceptional set, so that for each singular $g$
some $\sigma=\pm1$ makes $y=-\ii\sigma g$ have leading coefficient
of positive real part. By reflection $\calC_\chi(g)$ is a nonzero
constant multiple of $\calC_\chi(\ii y)$. The two arguments in
\eqref{mell} have even positive pole orders and leading coefficients
of positive real part. Their squares are $\pm16\pi^2\sigma g/f^2$.
For fixed $\chi$ a repeated argument would give an excluded sign
coincidence. Proposition~\ref{local} applies to all the pairs. The
$J_\chi$ are differentially algebraic over $K$, and $\partial$ differs
from $\partial_t$ by a nonzero factor in $K$, an invertible triangular
change on derivatives. As $G_\chi\ne0$ by the functional equation,
the linear combinations of disjoint pairs preserve independence,
a contradiction. Finally include any finite list of untwisted
arguments as additional pairs before passing to the base field.
The field observation gives the claim over $\FB$.
\end{proof}

\section{Periodic weights and rational endpoints}
Let $V_q$ denote the functions on $\Z/q\Z$ and $G_q$ those depending
only on $\gcd(n,q)$. These are the invariants under multiplication
by $U_q=(\Z/q\Z)^\times$, whose orbits are the gcd classes.
By divisor inversion the functions $\ind_{d\mid n}$, $d\mid q$,
form a basis of $G_q$. Put $X_d F(z)=d^{-1}F(z/d)$ for $d\in\Q_{>0}$.
Then $X_dX_e=X_{de}$ and $X_d\psi_n=\psi_{dn}$ for integral $d$.

\begin{lemma}\label{split}
Every $w\in V_q$ has a unique expansion
\[
 \calC_w=\sum_{\chi}\sum_{d\mid q^2}b_{\chi,d}(w)X_d\calC_\chi ,
\]
where $\chi$ ranges over the primitive characters of conductor
dividing $q$. The coefficients with $\chi\ne1$ all vanish precisely
when $w\in G_q$.
\end{lemma}
\begin{proof}
On a gcd class $h\mid q$ write $n=hl$ and expand $w(hl)$ on
$U_{q/h}$ in characters. Each character has a unique primitive
inducer $\chi$, obtained by taking the smallest modulus through which
each prime-power component factors. Retain the restriction
$(l,q/h)=1$. For $p^k\Vert q$ and $a=v_p(h)$, the local polynomial
multiplying the divisor series of $\chi$ is
\begin{equation}\label{factor}
 X_p^a\begin{cases}
 (a+1)(1-\chi(p)X_p)^2,&a<k,\\
 (a+1)-a\chi(p)X_p,&a=k .
 \end{cases}
\end{equation}
Indeed, before shifting by $a$, the local series of
$\tau(|hl|)\chi(l)\ind_{(l,q/h)=1}$ is $a+1$ in the first case and
$\sum_{j\ge0}(a+j+1)(\chi(p)X_p)^j$ in the second.
Divide by $(1-\chi(p)X_p)^{-2}$. The degree after shifting is at
most $k+1\le2k$. Multiply over $p\mid q$. The character accounts for
the sign at negative indices. This proves equality term by term in
the normalized $\psi_n$.

In a zero combination take the least $d$ with a nonzero coefficient
row. At $n=du$ for positive $u$ coprime to $q$ only that row
contributes, since $e\mid q^2$ and $e\mid du$ imply $e\mid d$.
Divide by $\tau(u)$ and use orthogonality on $U_q$, a contradiction.
Constants on each gcd class use only the trivial character. Conversely
if only that character occurs, the coefficient at $n=hu$ divided by
$\tau(h)\tau(u)$ is independent of the unit $u$. These indices
exhaust the class modulo $q$.
\end{proof}
\begin{theorem}\label{quotient}
For $w_1,\ldots,w_m\in V_q$ the differential transcendence degree
of their transforms over $\FB$ equals
$\dim_\C\Span\{w_j+G_q:1\le j\le m\}$ in $V_q/G_q$.
The affine linear equations from combinations in $G_q$ and their
derivatives generate all differential relations.
\end{theorem}
\begin{proof}
Drop the trivial character terms of Lemma~\ref{split}, which belong
to $\FB$. The other entries $X_d\calC_\chi$ are differentially
independent by Theorem~\ref{thm:twisted}. Constant row reduction
gives a basis of independent linear forms, since at each order of
differentiation the same full rank matrix acts on fresh variables.
Each discarded row is a linear expression in this basis plus a
known function. Elimination including all derivatives gives the
ideal assertion.
\end{proof}

For instance the transform for $3\mid n$ is
$(2X_3-X_3^2)\calC$, whereas that for $n\equiv1\bmod3$ is
differentially transcendental over $\FB$. The assertion in the
introduction about the entire correction follows as well, since
every finite Fourier sum belongs to $\FB$.

\begin{proof}[Proof of Theorem~\ref{windows}]
Put $w_r(n)=\e^{2\pi\ii rn}$. Integrating the signed Fourier series
\[
 D(x)=\frac{1}{2\ii}\sum_{n\ne0}\frac{\tau(|n|)}{n}\e^{2\pi\ii nx}
\]
gives
\begin{equation}\label{integral}
 4\pi z I_r(z)=\e^{-2\pi\ii rz}\calC_{w_r}(z)-\calC(z).
\end{equation}
The integration functionals are bounded on $L^2$ locally uniformly
in $z$, and the apparent poles cancel. Take $q$ divisible by the
denominators in $E$. In the Fourier basis of $V_q$ the invariant
space $G_q$ has coefficients constant on each $A_d$, $d\mid q$,
since units permute frequencies with the same reduced denominator
transitively. The span of the frequencies from $E$ therefore meets
$G_q$ in dimension $\#\{d:A_d\subseteq E\}$. The change
\eqref{integral} is affine and invertible over $\FB$, including on
successive derivatives. For each full group put
\[
 c_d(n)=\sum_{r\in A_d}w_r(n)=\sum_{e\mid(d,n)}e\mu(d/e).
\]
The second equality is divisor inversion. The relation is
\begin{equation}\label{hd}
 H_d^*(z):=\sum_{r\in A_d}\e^{2\pi\ii rz}I_r(z)
 =\frac{\calC_{c_d}(z)-\calC(z)\sum_{r\in A_d}\e^{2\pi\ii rz}}{4\pi z}
 \in\FB .
\end{equation}
Apply Theorem~\ref{quotient} and eliminate one variable from each full
group. Only $A_1,A_2$ are singletons. Every rational $0<r<1/2$
has a partner $1-r$ outside that open interval.
\end{proof}

\subsection{Piecewise polynomial weights}
Let $P$ be polynomial on each of finitely many subintervals of
$[0,1]$ with rational endpoints. For each right endpoint $r$ let
$P_r(X)$ be the left polynomial minus the right polynomial, using
zero to the right of $1$. Define $\TT=-\partial/(2\pi\ii)$. Then
\[
 Y_P(z)=\int_0^1P(x)D(x)\e^{-2\pi\ii zx}\,\dd x
       =\sum_{0<r\le1}P_r(\TT)I_r(z)
\]
by telescoping. The differences involve the full polynomials.
\begin{corollary}\label{piece}
The function $Y_P$ lies in $\FB$ exactly when $P$ agrees almost
everywhere with one polynomial on each open half-period. If all
interior changes of a family $P_j$ occur in $(0,1/2]$, its differential
transcendence degree is
$\rank_{\C(X)}((P_j)_r(X))_{j,\,0<r<1/2}$, using just the finitely
many breakpoints. For general rational breakpoints a finite row
reduction over differential operators gives the degree and all relations.
\end{corollary}
\begin{proof}
Remove the known terms at $1/2$ and $1$. If any change remains, take
the maximal degree $k$ of the differences there and let $a_r$ be their
coefficients at $X^k$. In \eqref{integral} the coefficient vector at
the top $\TT$ derivative in a basis of $V_q/G_q$ is
\[
 (4\pi z)^{-1}\sum_r a_r\e^{-2\pi\ii rz}(w_r+G_q).
\]
It is nonzero since the vectors used are nonzero and the exponentials
are independent over $\C$ by the Vandermonde determinant. Successive
derivatives involve a new highest derivative of an independent function
with nonzero coefficient. Hence the output is differentially transcendental.
The converse follows from the two known integrals.

For the first half-period apply Smith reduction over $\C[X]$ to the
matrix of differences. Both changes of basis have polynomial inverses
at $X=\TT$. Each nonzero diagonal operator on a different independent
function preserves independence by its highest derivative.

In general use \eqref{hd} to eliminate one endpoint $h$ in each
complete group, adjoining no unused endpoints. For $u=\e^{-2\pi\ii z/q}$
the substitution is
\[
 I_h=u^{qh}H_d^*-\sum_{r\in A_d\setminus\{h\}}u^{q(h-r)}I_r .
\]
Thus after known terms are removed the operator matrix has coefficients
in $\C(u)$, with $\TT c=c\TT+(u/q)c'(u)$. Reduce rows from the left.
In a column choose a nonzero entry $A$ of least order. For another
nonzero entry $B$ subtract the pivot row multiplied on the left by
$c\TT^{\deg B-\deg A}$, with $c$ the ratio of leading coefficients.
The order decreases. Repeating the Euclidean procedure and passing
to subsequent columns gives echelon form by invertible operations.
The nonzero rows are independent, since each pivot uses a function
absent from all later rows and introduces fresh highest derivatives
over the field of the other functions. The zero rows give equations
with known right sides. Inverting the row operations shows that these
equations and their derivatives generate all relations.
\end{proof}

\section{From changes of argument to a module}
The first row of Theorem~\ref{cost} follows from
Theorem~\ref{quotient}. The dimension is $q-\tau(q)$, and
a binary basis modulo $G_q$ is obtained by omitting one indicator
from each gcd class. With reflection available, the odd part has
dimension $(q-g_0)/2$, and each filter contributes at most one odd
direction. One indicator from each pair $\{a,-a\}$ with $a\ne-a$
suffices, since the singleton classes are gcd classes. This proves
the second row. For $q=1,2$ all weights belong to $G_q$.

Suppose henceforth that $q>2$. Put
\[
 \mathcal R_q=\C[X_p^{\pm1}:p\mid q].
\]
For typographical convenience we write $X_d=\prod_{p\mid q}X_p^{v_p(d)}$
when $d$ is a positive rational supported on these primes. This
identifies monomials with the dilation operators defined above.
Use Lemma~\ref{split} to assign to $w$ a polynomial row
\[
 b(w)=\left(\sum_{d\mid q^2}b_{\chi,d}(w)X_d\right)_{\chi\ne1}.
\]
Split the row into $b^+(w),b^-(w)$ according as $\chi(-1)=1,-1$.
There are $\varphi(q)/2-1$ even and $\varphi(q)/2$ odd coordinates.
Indeed evaluation at $-1\ne1$ splits the character group into two
equal parts before removing the principal character.

\begin{proposition}\label{module}
With algebraic arguments allowed, a weight $w$ is recoverable from
$w_1,\ldots,w_m$ if and only if each row $b^\pm(w)$ belongs to the
$\mathcal R_q$-module generated by the respective $b^\pm(w_i)$.
Recovery of every weight is equivalent to generation of both free
modules.
\end{proposition}
\begin{proof}
Reflection of the weight is obtained by negating the transform
at $-z$. This separates both parity components. A Laurent monomial
is realized by a rational dilation, proving sufficiency.

Conversely, expand the finitely many evaluations used in a proposed
recovery. At argument $g$ the terms indexed by $(\chi,d)$ have
the form $d^{-1}\calC_\chi(g/d)$ times a constant. All nontrivial
character terms, indexed by the character and the argument up to
sign, are differentially independent over $\FB$ by
Theorem~\ref{thm:twisted}. A target row outside the complex span
of the given rows would extend a row basis by one independent linear
form. By applying the same change of basis to every derivative it
would be differentially transcendental over the given data.

Project this linear span onto arguments of the form $\pm z/d$ with
$d$ supported on the primes of $q$. Each input row projects to zero
unless $g$ itself has this form, since every dilation in the finite
expansion is supported on those primes. In the basis $X_d\calC_\chi$
the surviving rows are nonzero scalar multiples of Laurent monomial
translates of the given rows, possibly reflected. The projection is
faithful on the target. This proves necessity for both signs. Finally
each primitive character in the list is itself a periodic weight,
so the targets include every coordinate row.
\end{proof}

Passing to the fraction field gives the lower bound $\varphi(q)/2$
from the odd coordinates. With complex weights pair every nontrivial
even character with a distinct odd one, taking their sum as one
filter. Take the unpaired odd character alone. Reflection recovers
both components of every pair. Lemma~\ref{split} then needs only
positive integer dilations. For binary weights the distinction
between the ring and its fraction field will be essential.

\section{Construction of binary filters}
We say that a weight is available if we have expressed its transform
using constant linear combinations, reflection and $X_d$ for positive
integers $d$ on the given functions, including $\calC$. Products of
weights in this section specify the values of a filter. We never
assume the product of two available weights is available.

\subsection{External divisibility conditions}
If $v$ has period coprime to $p$ and $a\ge1$, then
\begin{equation}\label{restrict}
 \calC_{v\ind_{p^a\mid n}}
 =(a+1)X_{p^a}\calC_{v(p^a\,\cdot)}
       -aX_{p^{a+1}}\calC_{v(p^{a+1}\,\cdot)} .
\end{equation}
Compare the terms for $v_p(n)=j\ge a$ using
$(a+1)(j-a+1)-a(j-a)=j+1$. In particular an available space of
weights stable under multiplication of the argument by units allows
any extra gcd conditions on disjoint prime coordinates. Apply
\eqref{restrict} successively and take differences. The assertion
holds for a stable parity subspace as well. A single available
weight need not supply its permuted copies.

Let $\mathcal J$ be the exact prime powers $m=p^k\Vert q$ other
than $2$. The unit group at $2$ is trivial. For $m\in\mathcal J$
let $V_m^0$ consist of the mean-zero functions on $U_m$, extended
by zero off the units. For $S\subseteq\mathcal J$ put
\[
 V(S)=\bigotimes_{m\in S}V_m^0 ,
\]
using constant factors outside $S$, even at nonunits. These spaces
have a combined basis of primitive characters of conductor dividing
$q$. In fact each nontrivial local character vanishes at the local
nonunits when extended by its primitive inducer, and the trivial
local character contributes the constant function. It suffices to
make every $V(S)$ available by Lemma~\ref{split}.

\subsection{A construction leaving one direction per subset}
For each nonempty $S$ choose a pair $\{\pm b_m\}$ in every $U_m$,
$m\in S$. The choices can depend on $S$. Write $\delta_a$ for a
class indicator on that coordinate and let $\pi_m$ subtract the
unit average on $U_m$ and set the other entries to zero. A basis
of $V_m^0$ is
\[
 h_m=\delta_{b_m}-\delta_{-b_m},\qquad
 \pi_m\delta_a\quad (a\in U_m\setminus\{\pm b_m\}).
\]
This follows by comparing values at the two distinguished units
modulo constant functions on $U_m$. Also
\[
 \pi_m\delta_{b_m}=\tfrac12
   \left(h_m-\sum_{a\ne\pm b_m,\ a\in U_m}\pi_m\delta_a\right).
\]
In the product basis pair tensors related by simultaneous reflection
up to sign. All except $\bigotimes h_m$ are paired. For one tensor
of each such pair use the binary weight obtained by replacing $h_m$
by $\delta_{b_m}$ and $\pi_m\delta_a$ by $\delta_a$. Reflect for the
other tensor. Expanding into mean-zero parts and multiples of unit
indicators, terms on proper subsets are available from those subsets
by \eqref{restrict}. In the top component, eliminate in decreasing
order of the number of coordinates outside the distinguished pairs.
The displayed formula gives the desired tensor with coefficient
$\pm2^{-j}$ for $j$ distinguished coordinates, plus terms already
eliminated. This uses $(\dim V(S)-1)/2$ filters. The missing tensor
has parity $(-1)^{|S|}$. In particular the even parts for singleton
subsets are already available without any missing direction.

\subsection{Sharing one binary filter between two subsets}
Suppose at most one coordinate has exactly two units. Choose that
coordinate as $m_*$ if present, and otherwise choose any coordinate.
Pair each nonempty even-cardinality $T$ with $S=T\mathbin{\triangle}
\{m_*\}$. Only $\{m_*\}$ is unpaired. The intersection contains
a coordinate $m$ with at least four units. Choose different
distinguished pairs there for the two subsets.

On $S$ form the product $o$ of local odd functions. At $m$ take $h_m$,
and at each other coordinate take opposite values $1,-1$ on each
unit pair and zero on nonunits. Form $e$ on $T$ by the same rule.
Then $o$ is odd and $e$ even, with disjoint supports. One binary
filter $w=\ind_{o=1}+\ind_{e=1}$ gives
\[
 w-w^\vee=o,\qquad w+w^\vee=|o|+|e|+e.
\]
Both absolute values are even pair indicators on $m$ times unit
conditions on other coordinates. They are available from the full
singleton even space and the unit indicator by \eqref{restrict}.
Hence both products are available. Each has nonzero coefficient on
its missing tensor, since each local factor has nonzero difference
at the distinguished pair. For $\{m_*\}$ select one unit from every
opposite pair in a single filter and use its odd part.

Thus one first recovers singleton even spaces, then the shared
products, then all $V(S)$ in increasing order of $|S|$. With
$j=|\mathcal J|$ the count is
\[
 \sum_{\varnothing\ne S}\frac{\dim V(S)-1}{2}+2^{j-1}
 =\frac{\varphi(q)}2,
 \qquad \sum_{S}\dim V(S)=\prod_{m\in\mathcal J}|U_m|=\varphi(q).
\]

\subsection{The coordinates of moduli three and four}
The only prime powers with two units are $3,4$. If both occur and
there is another coordinate $c$, we first treat $\{3,4,c\}$.
The other subsets, those meeting its complement, pair by toggling
$3$ as above. Each pair shares a coordinate outside $\{3,4,c\}$
with at least four units. There is no unpaired subset in this part,
so it costs half the sum of its dimensions.

Let $x,y$ be the nontrivial characters modulo $3,4$ respectively,
viewed as weights. On $U_c$ take representatives $b_j$ of the
opposite pairs for $1\le j\le l=\varphi(c)/2$, where $l\ge2$.
With cyclic indices $j+1$ put
\[
 u_j=\delta_{b_j}-\delta_{-b_j},\quad t_j=|u_j|,\quad
 t_0=1-\sum_{j=1}^l t_j,\quad M_j=t_j+\ind_{j=l}t_0 .
\]
For each $j$ take the four filters below.
\begin{align*}
 Z_j&=\ind_{u_j=1}+\ind_{xu_{j+1}=1},&
 P_j&=\ind_{x=1}M_j+\ind_{x=0}\ind_{u_j=1},\\
 R_j&=\ind_{y=1}M_j+\ind_{yu_{j+1}=1},&
 Q_j&=\ind_{xy=1}\big(\ind_{u_j=1}+\ind_{j=l}t_0\ind_{x=1}\big).
\end{align*}
The supports within each sum are disjoint, so the filters are binary.
Write $w^\pm=w\pm w^\vee$ here. We give the recovery in order.

First $Z_j^-=u_j$ and $P_j^+=t_j+\ind_{j=l}x^2t_0$. The last term
is a gcd condition. This gives all unit indicators on $c$.
Next
\[
 P_j^-=xM_j+(1-x^2)u_j,\qquad R_j^-=yM_j .
\]
Remove the term with $1-x^2$ by \eqref{restrict}. Summing gives
$x,y$, since $\sum M_j=1$. Their spans are stable under the respective
unit actions, so $xt_0,yt_0$ are available and we have $xt_j,yt_j$.
Furthermore
\[
 Z_j^+=t_j+x^2t_{j+1}+xu_{j+1},\qquad
 R_j^+=y^2M_j+y^2t_{j+1}+yu_{j+1}.
\]
The first two terms in each sum are available by \eqref{restrict},
giving $xu_j,yu_j$ for all $j$. Finally
\begin{align*}
 2Q_j^+&=(x^2y^2+xy)M_j,\\
 2Q_j^-&=(x^2y^2+xy)u_j+\ind_{j=l}t_0(xy^2+x^2y).
\end{align*}
In the first line remove $x^2y^2M_j$ and sum to obtain $xy$.
Recover $xyt_j$ by removing $xyt_0$ as before. In the second
line the only remaining unknown is $xyu_j$, since the other terms
impose external gcd conditions. This supplies the products of
$1,x,y,xy$ with $1,u_j,t_j-t_l$, spanning all required primitive
directions on the triple. The count is $4l=\varphi(12c)/2$.

\section{The obstruction at period twelve}
It remains to settle $q=12$ in Theorem~\ref{cost}. Use the characters
$x,y$ from the preceding section. The odd directions are $x,y$, and
the only nontrivial even direction is $xy$. For a binary filter $w$
write
\[
\begin{aligned}
 r&=w(1)-w(11),&s&=w(5)-w(7),& c&=w(2)-w(10),\\
 d&=w(4)-w(8),& e&=w(3)-w(9),&
 (a,b)&=((r-s)/2,(r+s)/2).
\end{aligned}
\]
For $t=X_2$, $v=X_3$ the coefficients of $w-w^\vee$ in the two
odd directions of Lemma~\ref{split} are
\begin{equation}\label{ab}
 \begin{aligned}
 A(t)&=a(1+t)^2+2ct(1+t)^2+dt^2(3+2t),\\
 B(v)&=b(1+v)^2+ev(2+v).
 \end{aligned}
\end{equation}
On units the odd difference is $ax+by$. Both $x(2)$ and $y(3)$
equal $-1$, giving the squares in \eqref{ab}. The gcd classes
$2,4,3$ give the remaining terms by \eqref{factor}. Only the unit
classes contribute to $xy$, with coefficient proportional to
\[
 E=w(1)+w(11)-w(5)-w(7).
\]

Suppose two binary filters suffice. Stack the two copies of each
quantity as a column and write $\wedge$ for a two-column determinant.
By Proposition~\ref{module},
\[
 A(t)\wedge B(v)=A(t)\wedge b+
       (A(t)\wedge(b+e))(2v+v^2)
\]
must be a unit of $\C[t^{\pm1},v^{\pm1}]$. Such units are monomials
times nonzero scalars. Indeed the width of the support along a generic
linear functional is additive under products. Thus $A(t)\wedge(b+e)=0$,
as otherwise both $v$ and $v^2$ occur. With
$\alpha=a\wedge b$, $\beta=c\wedge b$ and $\delta=d\wedge b$,
the coefficients of $A(t)\wedge b$ in ascending order are
\[
 \alpha,\quad 2(\alpha+\beta),\quad
 \alpha+4\beta+3\delta,\quad 2(\beta+\delta).
\]
If $\alpha=0$, vanishing of any two of the last three implies
vanishing of all three. Hence $\alpha\ne0$, $\beta=-\alpha$ and
$\delta=\alpha$. If the coefficient columns of $A(t)$ span two
dimensions, then $b=-e$ is integral. Otherwise $c,d$ are proportional
to $a$ by \eqref{ab}, so $c=-a$ and $d=a$, making $a$ integral.
In either case each filter has $r,s$ of the same parity. They belong
to $\{-1,0,1\}$ and cannot both be zero by $\alpha\ne0$.
Each filter therefore selects exactly one member of each unit pair.
This forces $E=0$ for both filters, losing the even direction.

Three filters suffice. Take
\[
 w_1=\ind_{n\equiv1\bmod 3},\qquad w_2=\ind_{n\equiv1\bmod 4},
 \qquad w_3=\ind_{n\equiv1\bmod 12}.
\]
The first two reflection differences give $x,y$, and
$2(w_3+w_3^\vee)=x^2y^2+xy$, with $x^2y^2\in G_{12}$.
For the alphabet $\{0,\pm1\}$ use $w_1-(w_3+w_3^\vee)$ and $w_2$.
The first difference under reflection is unchanged and the sum
recovers the missing even component. This proves Theorem~\ref{cost}.

\begin{example}
To recover the class $7\bmod12$ one can use just two of these
three filters. Select the odd indices from $1\bmod3$ using
\eqref{restrict} and subtract $1\bmod12$. This gives
\[
 \calC_{\ind_{n\equiv7\bmod12}}=
 (1+X_2^2)\calC_{w_1}-2X_2\calC_{w_1^\vee}-\calC_{w_3}.
\]
The lower bound concerns recovery of all classes by one fixed family.
\end{example}

\begin{remark}
An exhaustive check of \eqref{ab} requires only the five differences
and the even coefficient $E$. Among the $2^{24}$ ordered pairs of
binary filters, $5120$ pairs have a Laurent unit determinant. In
every one both even coefficients vanish. The accompanying script
also checks the construction for $12c$ using the local character
values. The proof above uses no enumeration.
\end{remark}

\section{Allowed weights at period twelve}
Let $S\subseteq\mathbb C$ contain at least two distinct values.
A filter with values in $S$ may use any subset of $S$. Replacing $S$
by $\alpha S+\beta$ with $\alpha\ne0$ preserves the cost since the
unfiltered transform is given.

\begin{theorem}[Allowed weights at period twelve]\label{thm:alphabet}
Allow nonconstant algebraic arguments and require recovery of all
classes modulo $12$. Two additional filters with values in $S$ suffice
if and only if there exist $U,V,W,Z,P,Q\in S$ such that
\begin{equation}\label{eq:alphabet}
 U+V\ne W+Z,\qquad U-V+W-Z=2(P-Q)\ne0 .
\end{equation}
Otherwise the minimum is three. At every other period $q>2$,
the minimum is $\varphi(q)/2$ for every such $S$.
\end{theorem}

\begin{proof}
The complex lower bound and the binary constructions in
Theorem~\ref{cost} settle all claims except the test for two filters
at period $12$.
Use the notation of Section~8, stacking the data of the two filters
as columns. By \eqref{ab}, the two odd columns are
\[
 A(t)=d+(a-d+2(c+d)t)(1+t)^2,\qquad
 B(v)=-e+(b+e)(1+v)^2 .
\]
These identities hold for arbitrary complex weights by linearity.
Proposition~\ref{module} requires $D(t,v)=A(t)\wedge B(v)$ to be a
nonzero scalar times a Laurent monomial, and the even column $E$
to be nonzero. These two conditions also suffice, since the even
coordinate is constant. Now $A'(-1)=B'(-1)=0$. Taking the partial
derivatives of the monomial at $(-1,-1)$ forces both exponents to
vanish. Thus $D$ is a nonzero constant.

If the values of $A(t)$ span two dimensions, comparison of the
$v^2$ coefficient forces $b=-e$. Otherwise $A(t)$ lies in the line
through $a=A(0)$, and $A(t)\wedge b=D$ forces $A(t)=a$.
Then $a=A(-1)=d$. Thus either both entries of $b$ or both entries
of $a$ belong to $S-S$.

Choose a row with nonzero even coordinate and write $(U,V,W,Z)$ for
its values at $1,11,5,7$. Then $U+V-W-Z\ne0$. At least one of
$(U-V\pm(W-Z))/2$ is in $S-S$. If that value is zero, the other
is $U-V\ne0$, since $a\wedge b\ne0$. Exchanging $W,Z$ if needed
gives \eqref{eq:alphabet}.

Conversely, put these four values in a first filter and take its
values at $3,9$ to be $Q,P$. Fill the other positions with $Q$.
The first entry of $B(v)$ is then the nonzero constant $P-Q$, and
the first entry of $E$ is nonzero. Use the second filter
$Q+(P-Q)\mathbf 1_{n\equiv1\bmod3}$. Its odd coordinates are
$(P-Q,0)$, so $D=-(P-Q)^2$. This proves sufficiency.
\end{proof}

\begin{corollary}[Three allowed weights]\label{cor:threeweights}
If $|S|=3$, two filters suffice at period $12$ exactly when an
invertible complex affine map takes $S$ to one of the sets
\[
 \{0,1,2\},\qquad \{0,1,3\},\qquad \{0,1,4\}.
\]
\end{corollary}
\begin{proof}
Rewrite \eqref{eq:alphabet} as $U+W+2Q=V+Z+2P$. The two multisets
of four entries are different. Otherwise $P\ne Q$ would force
$U=W=P$ and $V=Z=Q$, contrary to $U+V\ne W+Z$.
After collecting like terms we have a nonzero integer relation on
the three distinct values, with coefficient sum zero and sum of
positive coefficients at most four. All three coefficients must
be nonzero, since a relation on just two values would equate them.

Up to sign and relabelling, the relation therefore takes the form
\[
 m\alpha+n\beta=(m+n)\gamma,\qquad m,n>0,\quad m+n\le4 .
\]
Dividing by the greatest common divisor and exchanging the endpoints
if necessary leaves $(m,n)=(1,1),(2,1),(3,1)$. The map sending
$\alpha$ to $0$ and $\gamma$ to $1$ sends $\beta$ to $m+1$.

For the converse put $P=1,Q=0$. The following assignments satisfy
\eqref{eq:alphabet} and give explicit filters by the preceding proof.
\begin{center}
\begin{tabular}{c|rrrr|rr}
$S$ & $U$ & $V$ & $W$ & $Z$ & $U-V+W-Z$ & $U+V-W-Z$\\ \hline
$\{0,1,2\}$ & 2 & 0 & 0 & 0 & 2 & 2\\
$\{0,1,3\}$ & 3 & 1 & 0 & 0 & 2 & 4\\
$\{0,1,4\}$ & 4 & 1 & 0 & 1 & 2 & 4
\end{tabular}
\end{center}
\end{proof}

For instance, $S=\{0,1,4\}$ allows the two filters below, in
residue order from $0$ to $11$.
\[
 \begin{array}{c|rrrrrrrrrrrr}
 n\bmod12&0&1&2&3&4&5&6&7&8&9&10&11\\ \hline
 w_1&0&4&0&0&0&0&0&1&0&1&0&1\\
 w_2&0&1&0&0&1&0&0&1&0&0&1&0
 \end{array}
\]
The set $\{0,1,5\}$ requires three filters, since the two
successive gaps are in the ratio $1$ to $4$. The criterion is unchanged
by translating all weights or multiplying them by a common nonzero
complex number.

\subsection*{Reproducibility}
The source archive contains both Python scripts and their outputs
in \texttt{anc/}. The script \texttt{check\_filters.py} checks the binary
pairs at period $12$, the local identities in the construction for
$12c$ and the reconstruction of the class $7\bmod12$.
The script \texttt{check\_alphabet.py} enumerates the $3^6$ symbolic
assignments in \eqref{eq:alphabet} for $\{0,1,\lambda\}$ and checks
the three explicit constructions using \eqref{ab}. Both proofs are
independent of these finite checks.

\section*{Author contributions, AI assistance and review}
Rui Hao directed the research on separating residue classes with periodic filters and on the relation between these filters and Fourier transforms at rational endpoints.

OpenAI's ChatGPT and Codex assisted with proofs, computational checks and preparation of the English manuscript. This included deriving and testing the criterion for allowed weights at period twelve and the classification for three values. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}